\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern,tikz}
\pdfmapfile{+lm.map}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\abs}[1]{\left|#1\right|}
\DeclareMathOperator{\rank}{rank}
\title{Exact velocity correlations and signed loop expansions in a multi-ant lattice gas at half filling}
\author{T. daesaka}
\date{Revised 29 December 2026}
\begin{document}

\renewcommand{\labelitemi}{\ensuremath{\bullet}}
\sloppy
\maketitle
\begin{abstract}
We study the reversible synchronous Langton-ant lattice gas on the square lattice, with independent fair initial colors and independent half-filled directional channels. In this equilibrium the first nonzero velocity autocorrelation occurs at lag eight and equals $-1229/2^{44}$; at lag ten it is $5083920041236195/2^{93}$. These are exact finite contractions, not Monte Carlo estimates. A Walsh expansion identifies eight conserved sectors whose occupation-support graphs are space-time diamond lattices. Color contraction at fixed occupation support reduces to signed dyadic weights, characterized by a binary quadratic Gauss sum. All finite even subgraphs of each infinite sector are generated by elementary six-edge cycles, but admissibility and phase obstruct their use as cancelling moves. We classify cancellation residuals using connected components of a signed hexagon-flip graph and compare their counts and weighted masses at short lags. A first-return projection defines a memory kernel; absolute summability is established for an artificially attenuated family, not for the physical model. The long-time diffusion coefficient and asymptotic residual growth remain open.
\end{abstract}

\section{Introduction}
The Langton-ant rule is a simple deterministic interaction between a directed particle and a binary environment. Synchronous parity-flipping multi-ant versions with four Boolean velocity channels at each site are known in cellular-automaton modeling \cite{chopard,chopardbook,chopard2002}. We study this existing model, not a new collision rule. A fair-color, Bernoulli half-filled equilibrium is particularly useful because its invariant measure is uniform on the local Boolean variables. However, stationary one-time independence does not imply independence along a particle trajectory.

Our objective is to isolate the very weak finite-time memory of a tagged particle and express it in terms of local geometric information flow. The principal model-specific contributions are the exact short-lag correlations, a sector decomposition into diamond graphs, a phase-aware loop representation, and an exact finite classification of six-edge cancellation obstructions. Standard tools used below include Walsh orthogonality, binary cycle spaces, quadratic Gauss sums, and first-return amplitudes for unitary dynamics \cite{grunbaum}. We distinguish their general established content from their application to the ant gas. Frozen Lorentz mirror walks and their percolation geometry have also been studied \cite{ziff,rechtman}; our finite signed Walsh diagrams concern the dynamical occupation and color variables, not simply frozen single-particle loops. The companion manuscript \cite{parity} studies temporal independence of the color fields rather than the tagged velocity, and the two observables are not interchangeable.

\section{Model and equilibrium}
Let $d\in\Z/4\Z$ label directions $e_d=(1,0),(0,1),(-1,0),(0,-1)$. At each site $x\in\Z^2$, write $s(x)=(-1)^{B(x)}$ for the color and $n_d(x)\in\{0,1\}$ for the occupation of direction $d$. All channels rotate simultaneously and then stream:
\begin{align}
 B_{t+1}(x)&= B_t(x)\oplus\bigoplus_d n_{t,d}(x),\
 n_{t+1,d}(x+e_d)&=n_{t,d-s_t(x)}(x).
\end{align}
Here $\oplus$ denotes addition in $\F$. Our code uses $B=0$ for the positive turn; the companion paper \cite{parity} uses $B=1$ for the positive turn. Their color variable is therefore $1-B$ in our convention. This global relabeling preserves parity flips, the fair equilibrium and all particle trajectories. The site update is invertible: reconstruct the old color from the new color and the parity of the rotated occupations, then undo rotation; streaming is a permutation. A fair product measure on all five bits per site is invariant, first on even finite tori and then in the infinite-volume cylinder limit. The mean population is $\rho=2$ per site.

A passive tag follows the local rotation and streaming, even if its channel is empty. Simultaneous complementation of all occupation bits leaves color evolution and all trajectories unchanged. At half filling it interchanges the tag-conditioned occupied and empty measures. Hence the passive tag's trajectory law equals that of a tag conditioned to be a particle. Fix the initial heading; rotation and translation invariance ensure no dependence on this choice. We use incoming unit velocities $v_t$ and write
\[
 C_k=\E[v_0\cdot v_k],\qquad
 D_N=\frac{\E\abs{X_N-X_0}^2}{4N}
 =\frac14+\frac12\sum_{k=1}^{N-1}(1-k/N)C_k .
\]
Odd $C_k$ vanish pathwise because each turn exchanges axes. Stationarity makes this finite-time Green--Kubo identity exact.

\section{Walsh expansion and finite contraction}
For local input and rotated output five-bit states $X,Y(X)$, respectively, define the Walsh coefficient
\[
 L(H,A)=2^{-5}\sum_{X\in\F^5}(-1)^{H\cdot X+A\cdot Y(X)}.
\]
The corresponding coefficient $L_b$ at a prescribed tag turn $b=\pm1$ inserts $b\,\mathbf1_{s=b}$ into the sum. Thus each matrix is computable from just 32 physical states. Write the masks as $H=(h,n)$ and $A=(a,r)$, where $h,a$ are color bits and $n,r$ are four occupation-mask bits, not physical populations. Direct summation over the occupation bits yields
\begin{align}
 L((h,n),(a,r))&=\tfrac12\sum_{b=\pm1}
 b^{h\oplus a}\,\mathbf1_{r=R_b n\oplus a\mathbf1},\label{eq:L}\\
 L_b((h,n),(a,r))&=\tfrac12 b^{1\oplus h\oplus a}
 \mathbf1_{r=R_b n\oplus a\mathbf1} .
\end{align}
The mask $R_b$ rotates directions by $b$ and $\mathbf1=(1,1,1,1)$.

For even $k\ge4$, let $T=k-1$ and $\gamma=(x_0,\ldots,x_T)$ be a possible alternating-axis tag path starting at the origin. With $b_t$ prescribed by its internal turns,
\[
 W(\gamma)=\E\!\left[s_0(0)s_T(x_T)
 \prod_{t=1}^{T-1} b_t\mathbf1_{s_t(x_t)=b_t}\right].
\]
Rotation normalizes the first edge to east; reflection with simultaneous color inversion normalizes the second to north. Summing the first and last turn weights (rather than prescribing them) gives
\begin{equation}
 C_k=2(-1)^{k/2}\sum_{\gamma}W(\gamma),
 \label{eq:normalization}
\end{equation}
over $2^{k-3}$ representative paths. The relation follows from $v_k/v_0=i^k\prod_{t=0}^{k-1}s_t(x_t)$ in complex notation; the two endpoint sign sums supply the two colors in $W$. The first insertion transports to time 1 as a color mask at the origin and four outgoing occupied Walsh edges, because $s_0=s_1\prod_d(-1)^{n_{1,d}(e_d)}$. At time $T$ only the color mask at $x_T$ is prescribed.

Contracting $L,L_b$ over the matching mask variables gives $W$ exactly. Non-tag gates cannot create a nonempty support from an empty support, or conversely, by invertibility and orthogonality. All prescribed insertions lie in the common cone
\[
 \abs{x}_1\le t,\qquad \abs{x-x_T}_1\le T-t.
\]
It is therefore exact to set masks outside this finite cone to zero. Figure~\ref{fig:cone} shows the intersection in a one-dimensional spatial projection; each actual time slice is a subset of the two-dimensional lattice.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.58]
\fill[blue!14] (0,0)--(-2,2)--(1,5)--(3,3)--cycle;
\draw[gray,dashed] (0,0)--(-5,5) (0,0)--(5,5) (1,5)--(-4,0) (1,5)--(6,0);
\draw[thick,blue!70!black] (0,0)--(-2,2)--(1,5)--(3,3)--cycle;
\fill (0,0) circle (.12) node[below] {$x_0$};
\fill (1,5) circle (.12) node[above] {$x_T$};
\draw[->] (-5.3,0)--(-5.3,5.5) node[above] {$t$};
\node[blue!70!black] at (0.5,2.4) {common cone};
\end{tikzpicture}
\caption{Schematic common causal region. The projection uses $T=5$ and displacement $1$; the two backward/forward bounds must both hold.}\label{fig:cone}
\end{figure} At each internal time there is a color line from $x$ to itself at the next time and a directional occupation edge from $x$ to $x+e_d$ at the next time.

\begin{proposition}[Exact finite calculation]
At half filling,
\[
 C_2=C_4=C_6=0,\quad
 C_8=-\frac{1229}{2^{44}},\quad
 C_{10}=\frac{5083920041236195}{2^{93}}.
\]
\end{proposition}
The first four consecutive color fields in this equilibrium are mutually independent fair fields \cite{parity}. A passive tag chooses its position at time $t$ using only the earlier fields and its initial heading. Thus each of its first four turn signs is a fair sign conditionally on the previous fields. The expected products of two and four signs vanish, proving $C_2=C_4=0$ without contraction. By occupation complementation the same statements hold for the occupied tag. The vanishing of $C_6$ and the exact higher-lag values require the finite contractions described here; they are not consequences of four-field independence. We use exact integers, not tolerances. At lag eight, independently generated physical-state Walsh tensors and Boolean-support enumeration agree on all 32 paths and 3392 nonzero local-coefficient histories. There are nine nonzero path sums; their scaled numerators $2^{45} W(\gamma)$ are
\[
 -64,64,268,-4,-1024,-512,576,11,-544.
\]
At lag ten 58 of 128 representative paths are excluded by support constraints and the other 70 have nonzero path sums. The sum of path numerators on denominator $2^{94}$ is $-5083920041236195$. A second group-signature contraction checks all 128 signed values and reports absolute weights. These implementations share part of their occupancy decomposition, so they are not two wholly independent enumerations. The 128-path reference table contains $1,234,857,076$ nonzero diagrams; a complete algorithmically independent regeneration at lag ten is still outstanding. The archive includes per-path expected signatures, graph counts and SHA-256 hashes of the stored histograms, with historical run times when available. Peak RAM and transient input hashes were not measured in the historical run; the revised driver records input hashes for new runs and peak RAM when GNU time is available. No missing or timed-out path is treated as a zero contribution. The revised classifier was regression-tested on all 32 lag-eight paths and three nonzero lag-ten paths (55, 62, 109); these are not a new independent enumeration of lag ten. The source and path tables are supplied for reproducibility; the high-lag results are not a hand enumeration.

In particular $D_9=1/4-1229/(18\,2^{44})$. The all-lag independence hypothesis is false even at half filling; this does not imply any particular $D_\infty$.

\section{Eight space-time diamond sectors}
\begin{theorem}[Sector decomposition]
On a time layer $t$, let $a=d\bmod2$, $\kappa=a+t\bmod2$, and
\[
 H_\kappa(t)=\lfloor(t+\kappa)/2\rfloor,\quad
 V_\kappa(t)=t-H_\kappa(t).
\]
The labels $(\kappa,\xi,\zeta)$, where $\xi=x_1-H_\kappa(t)\bmod2$ and
$\zeta=x_2-V_\kappa(t)\bmod2$, are conserved by the trajectory of every velocity channel. Each of the eight labels defines a degree-four bipartite space-time graph. Its occupation-mask support is an even subgraph. After rescaling time, each graph is a diamond lattice of girth six.
\end{theorem}
\begin{proof}
Rotation exchanges axes and streaming changes the coordinate parity of the new axis, so the three labels are invariant. For a given label, each allowed vertex has two opposing input edges and two opposing output edges. Equation~\eqref{eq:L} preserves the parity of each opposing pair when it is rotated to the other axis: complementing both entries does not change the parity. Therefore the total degree is even. The first insertion also has even degree separately in its sectors, and the final occupancy support is empty.

For one value of $\kappa$, the four vectors from even to odd time vertices are
$(1,0,1)$, $(-1,0,1)$, $(0,1,-1)$, $(0,-1,-1)$; the other exchanges the spatial coordinates. Rescale $t$ by $1/\sqrt2$. The vectors have equal squared length $3/2$, all pairwise inner products $-1/2$, and sum zero. Their differences generate the even sublattice. No odd cycle exists; a four-cycle would equate two pairwise sums of the affinely independent direction vectors, forcing backtracking. Three distinct directions yield a simple cycle with successive increments $v_i, -v_j, v_l, -v_i, v_j, -v_l$, of length six.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.9,>=stealth]
\begin{scope}
\draw[->,thick] (-1,-.8)--(0,0); \draw[->,thick] (1,-.8)--(0,0);
\draw[->,thick,blue!65!black] (0,0)--(-1,.8); \draw[->,thick,blue!65!black] (0,0)--(1,.8);
\fill (0,0) circle (.06);
\node at (0,-1.25) {two incoming channels};
\node at (0,1.2) {two outgoing channels};
\end{scope}
\begin{scope}[xshift=5cm]
\foreach \a in {0,60,120,180,240,300}{\fill (\a:1) circle (.055);}
\draw[very thick,blue!65!black] (0:1)--(60:1)--(120:1)--(180:1)--(240:1)--(300:1)--cycle;
\node at (0,0) {$h$};
\node at (0,-1.4) {$F\longmapsto F\triangle h$};
\end{scope}
\end{tikzpicture}
\caption{Left: a single sector has two incoming and two outgoing channels at a vertex (spatial axes are different; shown schematically). Right: toggling the six edges $h$ preserves the even-degree constraint, but need not preserve admissibility or reverse contracted sign.}
\end{figure}
A diagram $F$ is a finite edge set in these eight sectors, counted once regardless of nonunique loop decompositions. Color lines couple the sectors. Because opposite pairs share a color bit, their two occupancy patterns are not independent. Nevertheless the two groups labeled $\eta=\xi+\zeta\bmod2$ separate at the occupancy-constraint stage: every cell has $\eta=x_1+x_2-t\bmod2$. Within each group the four sector variables interact through a $K_{2,2}$ compatibility graph, between the two $\kappa$ values. Color columns subsequently couple the two groups.

\section{Color contraction and phase selection}
For fixed $F$ and $\gamma$ the two-by-two color matrix $M_{t,x}$ is obtained by evaluating \eqref{eq:L} at the occupation masks specified by $F$ (using $L_b$ on the tag). The exact weight is
\begin{equation}
 W(F,\gamma)=\prod_x e_{\mathbf1_{x=0}}^\top
 \left(\prod_{t=1}^{T-1} M_{t,x}\right)e_{\mathbf1_{x=x_T}},\qquad
 W(\gamma)=\sum_F W(F,\gamma).
 \label{eq:weight}
\end{equation}
Products are in increasing time, with $e_0,e_1$ the basis vectors. When both opposing input mask pairs are odd, the two observed effective rotations must agree, say $\tau\in\{\pm1\}$. At a non-tag gate the admissible physical turn is then $b=\tau(-1)^a$, and
\[
 M_\tau=\frac{I+\tau J}{2},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Consecutive such gates on a color column satisfy the exact phase formula
\[
 \prod_{j=1}^r M_{\tau_j}=2^{-r/2}R\left(\frac\pi4\sum_{j=1}^r\tau_j\right).
\]
The other admissible non-tag gates have at most rank one, and every tag gate has at most rank one. Their admissible color constraints pin single bits or equate them. This gives exact zeroes through phase selection, not an approximation to weak interactions.

\begin{theorem}[Quadratic color sum]
For fixed occupation support, a fixed path, and any chosen intermediate color pins, the color sum is either zero by inconsistent affine constraints or
\[
 W=2^{-g}\sum_{y\in\F^d}(-1)^{q(y)}
\]
for a Boolean quadratic polynomial $q$. Here $g$ is the number of half-weight gates after boundary simplification and $d$ is the dimension of the affine space of allowed colors. If the polar form $B_q$ has rank $r$, the weight is zero when $q(u)+q(0)$ is nonzero for any $u\in\ker B_q$; otherwise
\[
 \abs{W}=2^{-g+d-r/2}.
\]
\end{theorem}
\begin{proof}
For both-odd pairs the compatible $b$ is affine in $a$ after binary encoding, and the sign $b^{h\oplus a}$ is quadratic in the color bits. For one odd pair the even pair pins $a$; the both-even gate pins $a$ and equates $h=a$. The tag pins $b$ and constrains $a$ linearly. Thus the global allowed colors form an affine space, and the sign is the sum of local quadratic exponents. On the radical a nontrivial character pairs the terms with their negatives by translation. Otherwise quotient by the radical and use a symplectic basis for the rank-$r$ alternating polar form. Each two-dimensional nondegenerate block contributes absolute factor 2, and each remaining radical variable factor 2. This gives the claimed dyadic form.
\end{proof}
All nonzero weights are thus $\pm2^{-e}$ for an integer $e\ge0$. The column contraction agrees with direct enumeration of all 364 lag-eight occupation/path diagrams, of which 253 have zero weight. It also permits integer-signature aggregation at lag ten, where independent full color histories are too numerous to store.

\section{Hexagon flips and their residuals}
\begin{theorem}[Geometric generation]
In an infinite diamond sector, every finite even edge set is a finite symmetric difference of six-edge cycles.
\end{theorem}
\begin{proof}
Choose one tetrahedral bond direction as reference, label the two sublattices $A_x,B_x$, $x\in\Z^3$, so that $A_x$ is adjacent to $B_x$ and to $B_{x+e_i}$ for $i=1,2,3$. The coordinates are supplied by the three independent differences of the other bond directions from the reference. Contract the perfect matching $A_xB_x$. The remaining edges are exactly the cubic lattice edges. Contraction is an isomorphism of finite-support binary cycle spaces: an even subgraph of matching edges alone is empty; conversely, a cubic even subgraph has a unique lift in which the matching edge at each vertex is included precisely when needed to make the degree at $A_x$ even (the degree at $B_x$ is then even as well).
Every finite cubic even subgraph is generated by elementary square faces, since each closed lattice walk can be reduced by commuting coordinate steps and cancelling reversals; the commutations add square boundaries. A square in the $i,j$ directions lifts to
\[
 A_x, B_{x+e_i}, A_{x+e_i}, B_{x+e_i+e_j},
 A_{x+e_j}, B_{x+e_j}, A_x.
\]
This is a six-edge cycle. The result follows by linearity.
\end{proof}

This theorem is geometric, not a sign-reversing involution. It need not hold within a restricted family of diagrams. If edges are fixed by boundary conditions or local constraint propagation, let $G_{\rm free}$ be the graph of unfixed edges. Differences of parity-compatible diagrams lie in its binary cycle space. Denoting by $H_6$ the span of its six-edge cycles, the quotient
\[
 \mathcal Q=\ker\partial_{G_{\rm free}}/H_6,
 \qquad \dim\mathcal Q=\abs{E}-\abs{V}+c-\rank H_6
\]
is an obstruction to moving between parity-compatible edge sets without changing a fixed edge. Rank tests in the raw finite cones give zero quotient dimension on all 32, 128 and 512 paths at lags 8, 10 and 12. After local propagation the dimension is one on three lag-ten and four lag-twelve paths, and zero on all other nonexcluded paths in this test. These ranks do not imply that both cosets contain a globally admissible nonzero diagram.

\subsection{Signed flip graph}
For each fixed path and exponent $e$, construct a graph with vertices the nonzero weight diagrams with $\abs W=2^{-e}$. Join $F,F'$ exactly when their symmetric difference is one elementary six-edge cycle and $W(F')=-W(F)$. This graph is bipartite by sign. A cancellation by disjoint direct flips is a matching. If a component contains $p$ positive and $n$ negative vertices, then at least $\abs{p-n}$ survive, and arbitrary opposite-sign pairings within the component (not necessarily direct flips) attain this lower bound. For direct matching it is only a lower bound; Hall obstructions can increase the residual. This distinction is essential. In particular:
\begin{itemize}
\item isolated vertices have no direct cancelling flip;
\item unbalanced nonsingleton components have a mandatory sign excess;
\item balanced components have zero aggregate weight, though a full direct matching may require an additional Hall check.
\end{itemize}
A greedy disjoint matching gives an upper bound on the minimum direct residual. Bounds can be summed by exponent; multiplying by $2^{-e}$ gives bounds on the corresponding absolute residual weights. Reflection normalization in \eqref{eq:normalization} contributes a factor two to these masses, not to diagram counts.

For an actual memory-kernel diagram, the vacuum constraints below must also be respected. A sufficient sign-reversal criterion valid for arbitrary exterior color data is that the changed column transfer products are proportional, with product of ratios $-1$, for every required vacuum-pin choice. In the finite graph we instead compare the exact contracted weights at a fixed path; this is weaker and does not assert a local involution valid with arbitrary surroundings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.82]
\draw[thick] (0,0)--(1.4,0)--(2.8,0);
\foreach \x/\sign in {0/+,1.4/-,2.8/+}{\node[draw,circle,fill=white,minimum size=7mm] at (\x,0) {$\sign$};}
\draw[thick,blue!65!black] (0,-.6)--(1.4,-.6);
\node[blue!65!black] at (.7,-1.05) {one matched pair};
\node at (2.8,-.6) {surplus};
\end{tikzpicture}
\caption{A schematic equal-exponent signed flip component: two positive vertices and one negative vertex force residual one. A direct matching can remove at most one pair. The edges represent admissible sign-reversing hexagon flips, not physical steps.}
\end{figure}
\subsection{Finite classifications and growth}
At lag eight the 111 nonzero vertices form 47 singletons, 26 two-vertex components and three four-vertex components. Every nonsingleton is balanced. A full direct matching in the balanced components cancels 64 vertices, leaving precisely 47. Among singletons, two have only zero partners in the larger supported-diagram graph, and 45 have nonzero geometric neighbors but no equal-magnitude opposite-sign partner. All supported diagrams have seven or eight simple sector loops. The isolated diagrams include 20 with the loop-length profile $(6,6,6,6,6,6,10,10)$. Thus the presence of many six-edge loops is not in itself a cancellation criterion.

At lag ten we enumerated the signed-flip graph for all 128 representative paths, comprising 1,234,857,076 nonzero diagrams. For each path, the signed weight, absolute weight, and number of nonzero diagrams agree exactly with the earlier group-signature calculation. Vertices are stored by compatible pairs of four-sector configurations; edges are generated by altering exactly one sector by a six-edge cycle. A union-find pass records component imbalances and a disjoint greedy matching is maintained concurrently. No maximum matching is claimed for lag ten.

\begin{table}[ht]
\centering
\caption{Exact finite signed-graph classification. Counts are on representative paths; masses include the reflection factor.}
\small
\begin{tabular}{lrr}
\toprule
Quantity & $k=8$ & $k=10$\\
\midrule
Nonzero diagrams & 111 & 1,234,857,076\\
Signed flip edges & 38 & 257,981,869\\
Isolated diagrams &47 & 809,136,270\\
Balanced components &29 & 169,752,446\\
Unbalanced components &47 & 825,264,586\\
Maximum component size &4 &64\\
Component imbalance (lower bound) &47 & 825,551,878\\
Greedy direct residual (upper bound) &47 &826,393,920\\
\midrule
Before flips: absolute mass & $7.04347\times10^{-10}$ & $1.23169\times10^{-10}$\\
Residual mass, lower bound & $3.39639\times10^{-10}$ & $9.20924\times10^{-11}$\\
Residual mass, upper bound & $3.39639\times10^{-10}$ & $9.21799\times10^{-11}$\\
\bottomrule
\end{tabular}
\label{tab:residual}
\end{table}

The exact lower and upper bounds on the lag-ten residual mass are respectively
$456019353576656093/2^{92}$ and $456452599650044421/2^{92}$.
At lag eight the nonzero absolute mass is $12391/2^{44}$ and the residual mass is $5975/2^{44}$. At lag ten the nonzero absolute mass before hex flips is $152475834544511189/2^{90}$. The minimum direct residual grows by a factor between $1.75649\times10^7$ and $1.75829\times10^7$ from lag eight to lag ten. Yet its weighted mass decreases to between $0.271147$ and $0.271406$ times its lag-eight value. The residual fraction of all vertices increases from 42.34\% to 66.85--66.93\%; the residual fraction of absolute weight increases from 48.22\% to 74.77--74.84\%. In particular the local hexagon mechanism alone does not remove a large fraction uniformly in these two instances.

The exponent histogram explains the count/mass disparity. For the component-imbalance residual, the most frequent exponent shifts from $e=38$ (22 diagrams) at lag eight to $e=74$ (63,248,981 diagrams) at lag ten; the latter weighted histogram instead peaks at $e=54$. The range of exponents is 36--45 and 44--95, respectively. A two-point growth quotient is not an asymptotic growth exponent. All identified nonzero diagrams have nonempty intermediate occupation cuts, but diagrams with zero ordinary weight may become nonzero under the vacuum projections considered below. Thus the ordinary signed graph is not claimed to be the complete first-return diagram graph at longer lags.

For a direct cancellation within any component, an exact matching characterization follows from the bipartite deficiency form of Hall's theorem:
\[
 r=p+n-2\nu=n-p+2\max_{S\subseteq P_C}
 (|S|-|\mathcal N(S)|),
\]
where $P_C$ is its set of positive vertices, $\mathcal N(S)$ denotes the negative neighbors of $S$, and $\nu$ is the maximum matching size. The imbalance bound retains only the unavoidable sign excess; further Hall defects may occur. The gap between our lower and upper bounds at lag ten is 842,042 vertices (about 0.102\% of the lower bound), so the finite residual size is well constrained even without a billion-vertex optimal matching.

\section{Memory and long-time limitations}
In the frame of the tag, let $M$ be one reversible equilibrium environment update, $b(\omega)$ its turn and $Tf(\omega)=ib(\omega)f(M\omega)$. To justify this reduction, first use an even square torus and append a uniformly distributed passive tag channel (position and incoming heading), independently of the equilibrium environment. For each fixed old environment the tag update is a permutation of the channels; the joint update is invertible and preserves the product law. Translate the tag to the origin and rotate its incoming heading to the reference axis. The joint map commutes with translations and quarter rotations, and its quotient by this free tag-frame action is invertible and preserves the induced environment law, which is the original equilibrium. The same assertion holds for infinite-volume cylinder functions by finite propagation. Multiplication by $ib(\omega)$ has unit modulus, so $T$ is unitary on $L^2$. Reflection gives real moments and the odd moments vanish; $C_k=\langle1,T^k1\rangle$. Set $V=T^2$, $P=|1\rangle\langle1|$, $Q=I-P$, and define
\[
 K_m=\langle1,V(QV)^{m-1}1\rangle,\quad
 G(z)=\sum_{m\ge0} C_{2m}z^m,\quad K(z)=\sum_{m\ge1}K_mz^m .
\]
Inserting $P+Q$ at all intermediate steps proves the first-return renewal relation
\[
 G(z)=\frac{1}{1-K(z)},\qquad
 D(z)=\frac{1+K(z)}{4(1-K(z))}\quad (|z|<1).
\]
Here $D(z)=1/4+(1/2)\sum_{m\ge1} C_{2m}z^m$ is the Abel-type generating function for the transport coefficients, not the finite-time $D_N$ defined in Section 2. This is the standard unitary first-return framework \cite{grunbaum}. In the Walsh basis $Q$ excludes exactly the empty support, including the color lines. Thus $K_m$ is a sum over histories avoiding vacuum at every intermediate even time. Applying the same renewal identity to $T$ itself, its moment series is $G(z^2)$, so the odd first-return amplitudes vanish and its even amplitudes equal $K_m$. This justifies imposing avoidance at every intermediate time after summing histories. For a fixed occupation diagram with empty occupation cuts, exclusion is implemented by inclusion-exclusion over simultaneous color-vacuum pins on those cuts. One cannot in general reuse the ordinary contracted weight: zero ordinary weights may become nonzero upon such projections. At lags eight and ten, $K_4=C_8$ and $K_5=C_{10}$ because earlier kernel coefficients vanish.

\begin{proposition}[Activity and an attenuated convergence domain]
For an all-time vacuum-avoiding history of physical length $k$, the number $g_{\rm bg}$ of non-tag gates with at least one odd opposing mask pair satisfies
\[
 g_{\rm bg}\ge\lfloor(k-1)/3\rfloor.
\]
If each such gate is multiplied by an auxiliary parameter $\lambda$, retaining all tag factors, the resulting first-return series is absolutely summable for $|\lambda|\le1/16$.
\end{proposition}
\begin{proof}
The input opposing-pair parities determine occupancy. Indeed, if $q_t(x)$ is the output parity on axis $j$ and $u_t(x)$ its positive-direction output bit, the next-layer parity satisfies
\[
 u_t(x)\oplus u_t(x+2e_j)=p_{t+1,j}(x+e_j)\oplus q_t(x+2e_j).
\]
On each line the finite-support boundary condition makes this difference equation unique. Two consecutive layers with zero opposing-pair parity imply zero occupancy on their common cut. Three consecutive such layers imply two adjacent empty occupation cuts; the intervening local relation $0=R_b0\oplus a\mathbf1$ forces zero output color mask, hence vacuum. This excludes three consecutive inactive layers in an all-time first-return history. Whenever an odd opposing pair occurs, an additional odd pair in the same sector is required by even-cut parity. Since each cell has at most one pair from that sector, at least one is off-tag. This proves the stated coarse bound.

Compare the absolute local weights with a nonnegative history process: replace the four half-weight branches at each odd non-tag gate and each tag gate by probabilities $1/4$ and retain deterministic ordinary even gates. The initial state is the empty Walsh mask in the tagged frame and the endpoint projection is onto the same mask. The branch tags distinguish the two possible physical turns and change the frame by the corresponding translation and rotation, so even coincident output masks are distinct branches. At an odd non-tag gate there are four branches of absolute weight $1/2$ (two choices of the output color mask and two possible turns); at an even non-tag gate they combine to one weight-one transition. With a prescribed input mask these probabilities have row sum one; shifts of masks are permutations and all gates outside the finite support and tag have the identity vacuum transition. At each tag step the four branches likewise have absolute weight $1/2$ and comparison probability $1/4$. Consequently the composition is stochastic before restrictions. Killing the comparison histories at their first return to the global empty mask imposes precisely the all-intermediate-time nonvacuum restriction. Let $p_k$ be the resulting first-return probability; $\sum_k p_k\le1$. The ratio of absolute attenuated history weight to its comparison probability is $2^k(2|\lambda|)^{g_{\rm bg}}$. For $|\lambda|\le1/16$ it is at most $8(16|\lambda|)^{\lfloor(k-1)/3\rfloor}$. Summing first-return histories yields
\[
 \sum_{m\ge M}|K_m(\lambda)|\le
 8(16|\lambda|)^{\lfloor(2M-1)/3\rfloor}.
\]
At the endpoint summability follows from the comparison probabilities themselves. The auxiliary $\lambda$ is not a density parameter.
\end{proof}

At the physical value $\lambda=1$ the preceding bound does not establish convergence. For example, a sufficient entropy estimate after all legitimate phase cancellations, including vacuum pins, would be
\[
 N_{k,e}\le C k^p(2-\delta)^e
 \quad(\delta>0),
\]
where $N_{k,e}$ counts residual terms of absolute weight $2^{-e}$. The norm bound on local half-weight gates gives $e\ge(k-2)/2$ for the boundary-simplified contraction, so this hypothetical estimate would give exponential decay. It is not established by our two lags. A count growth rate alone is also insufficient: effective exponents and signs matter. For ordinary unpinned diagrams one can obtain a coarse combinatorial bound: the common cone contains $O(k^3)$ cell/axis slots, a nonzero weight of exponent $e$ has at most $2e$ half-weight gates by the transfer-matrix norm bound, and these contain at most $4e$ odd pairs. Parity reconstruction is injective, so the number of diagrams at a given exponent is at most
\[
 2^{k-3}\sum_{j=0}^{\min(4e,\,\lceil c k^3\rceil)}
 {\lceil c k^3\rceil\choose j}
\]
for a sufficiently large constant $c$. This is a genuine upper bound, but not strong enough to imply convergence; it also does not count the extra pin choices in the irreducible inclusion-exclusion. The finite observations guide, rather than prove, the required entropy estimate.

Unitarity yields $\sum_m |K_m|^2\le1$ by telescoping the squared norms of $(QV)^m1$; this does not imply $\ell^1$ summability. If $\mu$ is the spectral measure of $V$ at $1$, then
\[
 D_{2M}=\frac14\int F_M(\theta)\,d\mu(\theta),
 \qquad F_M=1+2\sum_{m=1}^{M-1}(1-m/M)\cos m\theta .
\]
A continuous spectral density relative to normalized Haar measure near zero would yield $D_\infty=f(0)/4$. Neither that regularity nor a finite diffusion limit is proved here.

\subsection{A finite-volume obstruction}
The infinite-volume spectral measure of $V$ at $1$ has infinite support. To see this, the function $T^k1$ is the product of the first $k$ turn signs times $i^k$. For $k\ge2$ set $t=k-1$, and prescribe an alternating-axis monotone staircase of the tag up to time $t$. Compare initially empty occupations with an otherwise identical configuration containing one particle at a point $z$ of coordinate sum $2t-1$. Choose its heading and the colors along a descending alternating-axis path of $t-1$ steps ending at the final tag site $x_t$, of coordinate sum $t$. The path before arrival is disjoint from the earlier tag sites, which have coordinate sum less than $t$. At time $t-1$ this particle arrives at $x_t$ and changes its color for the tag at time $t$; the earlier turn signs are unchanged. The construction uses only a finite causal neighborhood, hence is witnessed on positive-measure cylinders. It follows that each $T^k1$ for $k\ge2$ is linearly independent of its predecessors. In particular the even powers generate an infinite-dimensional cyclic subspace.

On a finite torus the analogous kernel function $K_L(z)$ is rational inner: the finite spectral measure is atomic, and the Cayley transform of its Carath\'eodory function has boundary modulus one except at removable exceptional points. If the coefficients had a uniform absolute tail, $\lim_{N\to\infty}\sup_L\sum_{m>N}|K_m(L)|=0$, finite propagation would imply that $K_L$ converges uniformly on the closed disk to $K$. The latter would then be continuous and inner, hence a finite Blaschke product. Its associated spectral measure, supported on the finitely many points with $K=1$, would be finite atomic, a contradiction. Thus this particular uniform finite-volume route to convergence is excluded; it does not disprove infinite-volume absolute summability. In fact, by the same inner-function argument, absolute summability of the physical kernel would require $\sum_m |K_m|^2<1$ and therefore a nonzero absolutely continuous spectral component \cite{grunbaum}.

\section{Discussion}
The geometric result eliminates a tempting explanation for residuals: they are not new topological cycles of the unrestricted diamond lattice outside the span of hexagons. The remaining difficulties come from fixed edges, inter-sector compatibility, and the contracted color phase. The sign-component classification provides a reproducible finite counting problem and distinguishes geometric generation from cancellation. Extending this calculation to unbounded time requires either more powerful phase-compatible multi-cycle moves or a new entropy bound including vacuum-avoidance. The finite lag results should not be extrapolated to claim absolute convergence or a diffusion coefficient.

\paragraph{Data and code.} The accompanying archive contains Python and C++ exact contractions, path-level tables and rank/flip summaries. Lag-eight results admit multiple independent validations; the lag-ten full comparison uses two implementations with shared occupancy decomposition for part of the computation. The archival version is a draft: author information, independent audit, and venue-specific disclosures are to be supplied before submission.
\paragraph{Generative AI disclosure (draft).} Generative AI was used extensively in the mathematical development, code, testing and manuscript preparation. Internal exact checks are not independent human peer review; the responsible author must review the results and disclosure.


\begin{thebibliography}{9}
\bibitem{chopard} B. Chopard, \emph{Cellular automata and lattice Boltzmann modeling of physical systems}, lecture notes, University of Geneva, section on the Langton ant. \url{https://cui.unige.ch/~chopard/FTP/USI/chopard_v3.pdf}.
\bibitem{chopard2002} B. Chopard, A. Dupuis, A. Masselot and P. Luthi, Cellular automata and lattice Boltzmann techniques: An approach to model and simulate complex systems, \emph{Adv. Complex Syst.} \textbf{5}, 103--246 (2002). \url{https://doi.org/10.1142/S0219525902000602}.
\bibitem{chopardbook} B. Chopard and M. Droz, \emph{Cellular Automata Modeling of Physical Systems}, Cambridge University Press (1998).
\bibitem{ziff} R. M. Ziff, X. P. Kong and E. G. D. Cohen, Lorentz lattice-gas and kinetic-walk model, \emph{Phys. Rev. A} \textbf{44}, 2410--2428 (1991). \url{https://doi.org/10.1103/PhysRevA.44.2410}.
\bibitem{rechtman} A. Rechtman and R. Rechtman, Equivalence of deterministic walks on regular lattices on the plane, \emph{Physica A} \textbf{466}, 69--78 (2017). \url{https://doi.org/10.1016/j.physa.2016.08.077}.
\bibitem{parity} Companion manuscript, \emph{Exact temporal independence and geometric memory in a synchronous Langton-ant lattice gas}, revised draft (29 December 2026).
\bibitem{grunbaum} F. A. Gr\"unbaum, L. Vel\'azquez, A. H. Werner and R. F. Werner, Recurrence for discrete time unitary evolutions, \emph{Commun. Math. Phys.} \textbf{320}, 543--569 (2013). \url{https://arxiv.org/abs/1202.3903}.
\end{thebibliography}
\end{document}